\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype,xcolor}
\usepackage[letterpaper,margin=1in,headheight=14pt,headsep=17pt,footskip=29pt]{geometry}
\definecolor{ink}{HTML}{153452}
\definecolor{accent}{HTML}{006C68}
\usepackage[colorlinks=true,allcolors=accent,pdftitle={Exact strong converses for lossy index coding},pdfauthor={Sebastian Ben Daniel},pdfsubject={},pdfkeywords={}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\E}{\mathbb E}

\newcommand{\bits}{\{0,1\}}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\vspace{12pt}

\newcommand{\ind}{\mathbf{1}}

\newtheorem{remark}[theorem]{Remark}

\providecommand{\R}{\mathbb R}
\providecommand{\Z}{\mathbb Z}
\providecommand{\Aut}{\operatorname{Aut}}
\providecommand{\Unif}{\mathrm{Unif}}
\providecommand{\gn}{\operatorname{gn}}
\providecommand{\DKL}{D}
\providecommand{\Hbin}{h_2}
\providecommand{\cH}{\mathcal{H}}
\providecommand{\cX}{\mathcal{X}}

\providecommand{\cS}{\mathcal{S}}

\providecommand{\cC}{\mathcal{C}}
\providecommand{\cN}{\mathcal{N}}

\providecommand{\bh}{\beta_{\cH}}
\providecommand{\bd}{\beta_{D}}
\providecommand{\bP}{\mathbf{P}}
\providecommand{\bD}{\boldsymbol{\Delta}}
\providecommand{\bQ}{\mathbf{Q}}

\providecommand{\bu}{\mathbf{u}}
\providecommand{\bw}{\mathbf{w}}
\providecommand{\bv}{\mathbf{v}}
\providecommand{\br}{\mathbf{r}}
\providecommand{\bl}{\boldsymbol{\ell}}
\providecommand{\bone}{\mathbf{1}}
\providecommand{\bits}{\{0,1\}}
\providecommand{\E}{\mathbb{E}}
\providecommand{\ind}{\mathbf{1}}
\providecommand{\poly}{\mathrm{poly}}
\providecommand{\supp}{\operatorname{supp}}
\begin{document}
\title{\bfseries\color{ink}Exact strong converses for lossy index coding}
\author{Sebastian Ben Daniel\\ \small Ben-Gurion University of the Negev\\ \small\texttt{sebastia@post.bgu.ac.il}}
\date{15 December 2026}
\maketitle
\thispagestyle{empty}

\begin{abstract}
Local success tests on a product distribution obey a joint bound governed by the zero-error broadcast rate of the side-information pattern. We prove this combinatorially and turn it into a mutual-information inequality that is not implied by Shannon inequalities alone. As an application, we determine the exponential rate of joint decoding success below the optimum in lossy index coding. A sender observes independent memoryless sources, and each receiver knows a subset of the raw sources and requests a lossy reconstruction of one source. For arbitrary groupcast side-information patterns, both finite-alphabet and quadratic Gaussian exponents reduce to an optimization over atypical source blocks: the cost of the atypical type or energy plus the rate deficit of a zero-error index code. The formulas allow list decoding; on vertex-transitive graphs they give an affine low-rate regime for the Gaussian exponent. At the first-order threshold the formula gives the optimal rate. For unicast patterns with finite alphabets this rate also follows from the network separation theorem of Tian, Chen, Diggavi, and Shamai. We prove it for groupcast patterns and standard Borel sources, and give explicit hypotheses for noisy common channels.
\end{abstract}

\section{Introduction}

Side information can let one bit do the work of two: when one receiver knows $Y$ and wants $X$, and the other knows $X$ and wants $Y$, broadcasting $X\oplus Y$ suffices. More complicated patterns lead to the zero-error index-coding problem \cite{BK98,BBJK11,AHLSW08,BKL13}. We ask the corresponding question about local tests on independent inputs, without assuming finite alphabets, deterministic decoding, or a noiseless transcript. If each test passes only a small fraction of its demanded input for every possible value of its side information, how often can all tests pass together?

\subsection{Results}
The answer is controlled by the \emph{exact} weighted zero-error broadcast rate $\beta_{\mathcal H}$ of the side-information pattern. If every test on source $i$ has conditional acceptance cap $2^{-r_i}$, then joint acceptance is at most $2^{-\beta_{\mathcal H}(\mathbf r)}$. The inequality holds on arbitrary measurable product spaces. The weights capture the difference between pooling all the local requirements and treating each requirement separately. For example, mutually informed pairs can share a cost, whereas on a directed acyclic dependency graph the costs add.

For any common transcript $Z$, including a noisy or continuous one, a likelihood-ratio argument gives
\[
 I(X;Z)\ \ge\ \beta_{\mathcal H}
 \left(\left(\min_{a:\,d(a)=i} I(X_i;Z,X_{\Gamma_a})\right)_i\right).
\]
Here receiver $a$ demands source $d(a)$ and observes the side-information coordinates $\Gamma_a$. The exact graph-dependent coefficient matters. For the Sun--Jafar unicast instance, the Shannon relaxation allows a cost of $5/2$ bits per source bit, while the inequality forces a mutual-information cost of at least $28/11$ when all receivers decode losslessly \cite{SJ15}. Section~\ref{sec:nonshannon} makes this separation precise for a linear supporting inequality.

Our main coding application is an exact strong converse. Below the optimal broadcast rate $R^*$, the probability that all receivers succeed is exponentially small. For finite alphabets, with source laws $P_i$, targets $\Delta_i$, and list rates $\ell_i$, the exponent at broadcast rate $R$ is
\[
 \min_{\mathbf Q}\left\{\sum_i D(Q_i\|P_i)
   +\Big[\beta_{\mathcal H}\big(((R_i(Q_i,\Delta_i)-\ell_i)_+)_i\big)-R\Big]_+\right\}.
\]
The minimum is over source laws with feasible distortions, and $R_i(Q_i,\Delta_i)$ is the point-to-point rate-distortion function at law $Q_i$. For independent Gaussian sources under squared error, empirical energies replace types and Gaussian divergence replaces the discrete divergence. On vertex-transitive digraphs, the Gaussian exponent can have a low-rate affine regime. In that regime a favorable downward fluctuation in all source energies pays for itself only up to a critical variance. Below the corresponding rate, the best contribution comes from holding the variance at that level and paying the remaining rate deficit. When this regime is nonempty, the two branches meet with slope $-1$ but different curvatures.

\subsection{Proof overview}
The starting point is the confusion graph of index coding: an independent set consists of message tuples that every receiver can distinguish using its side information. To extract one from the local tests, repeat the product experiment and sample a separate random codebook for each input. For a tuple that passes the tests, the conditional acceptance caps control the chance that a different label for the same demanded coordinate also passes. The surviving uniquely passing tuples are a large independent set. Covering the label space by XOR translates of that set converts its density into a zero-error broadcast. The proof uses the same graph symmetry that underlies fractional coloring \cite{BKL13}, but the independent set now comes from tests on general product spaces.

To lift the bound to mutual information, use a likelihood-ratio test for each receiver. Under the product of the input and transcript marginals, Markov's inequality gives the local caps. Under the true joint law the tests hold on typical repetitions. The global change of measure then bounds how much mutual information is needed to make their conjunction typical. For exponents, condition instead on a tuple of types or radii. The local caps follow from type-class counting or spherical cap bounds. For achievability, cover the atypical region, index-code the quantizer labels, and keep the largest broadcast classes when the available rate is too small to keep them all. This yields matching exponents rather than just a bound on the probability of success.

\subsection{Relation to prior work}
Minrank and the subsequent confusion-graph and fractional-coloring formulations give complementary ways to study the zero-error rate \cite{BBJK11,AHLSW08,BKL13}. Langberg and Effros establish the vanishing-error versus zero-error equivalence for index coding \cite{LE11}. The finite-alphabet formula above recovers the classical single-source correct-decoding exponent when there is one receiver and no list \cite[Chapter~9]{CK11}; the new term is the exact graph-dependent deficit. In place of controlling how far the joint success set must expand, the proof controls its density directly via a zero-error code.

At first order our formula is $\beta_{\mathcal H}((R_i(P_i,\Delta_i+))_i)$ under expected distortion or vanishing excess-distortion probability, with $+$ denoting a right limit. For unicast patterns with finite alphabets and expected distortion this is a specialization of the network separation theorem of Tian, Chen, Diggavi, and Shamai \cite[Theorem~2]{TCDS14}: place each independent source at the sender and at the receivers that know it, use a common noiseless broadcast, and invoke zero-error equivalence. That theorem reconstructs each source at a single destination, so as stated it does not cover groupcast patterns in which several receivers demand the same source; its concluding Section~VII notes that the finite-alphabet assumption can be relaxed. The exact exponents do not follow from that first-order theorem. Unal and Wagner consider the broader Heegard--Berger formulation and analyze a Gaussian analogue of the odd cycle \cite{UW16,UWGaussian}. Our side information consists of raw components of independent sources, and receivers demanding the same source share a distortion target. We handle arbitrary groupcast patterns under these assumptions, including continuous sources under explicit integrability conditions. The common noisy-channel extension and its limitations are in Section~\ref{sec:channel}. Theorem~\ref{thm:gc-local} and the unicast case of Theorem~\ref{thm:sc-lossless} also appear in the author's working paper \cite[Section~7]{caw}.

All logarithms are binary unless written $\ln$. We use $(x)_+=\max\{x,0\}$, $\log^+(x)=\max\{0,\log x\}$ for $x>0$, relative entropy $D(Q\|P)$ in bits, and binary entropy $h_2$.

\section{Local tests for groupcast index coding}
\label{sec:groupcast}

\begin{definition}[Groupcast instances and broadcast rate]
A \emph{groupcast index coding instance} $\cH = ([m], \{(d(a), \Gamma_a)\}_{a=1}^L)$ consists of $m$ sources indexed by $[m] = \{1, \dots, m\}$ and $L \ge 1$ receivers, where receiver $a \in [L]$ demands source $d(a) \in [m]$ and observes the side-information subset $\Gamma_a \subseteq [m] \setminus \{d(a)\}$. (The single-unicast case corresponds to $L = m$, $d(i) = i$, and a loopless directed graph $D = ([m], E)$ with out-neighborhoods $\Gamma_i$.)

For integer message lengths $\bl = (\ell_1, \dots, \ell_m) \in \Z_{\ge 0}^m$, let $c_{\cH}(\bl)$ be the minimum broadcast length (in bits) of a zero-error deterministic groupcast index code on $\prod_{i=1}^m \bits^{\ell_i}$ such that every receiver $a \in [L]$ recovers $w_{d(a)}$ from the broadcast and $w_{\Gamma_a}$ on \emph{every} input tuple $\bw = (w_1, \dots, w_m)$. For nonnegative real demand vectors $\br \in \R_{\ge 0}^m$, define the asymptotic zero-error groupcast broadcast rate
\[
  \bh(\br) := \lim_{k \to \infty} \frac{c_{\cH}(\lceil k\br \rceil)}{k} = \inf_{k \ge 1} \frac{c_{\cH}(\lceil k\br \rceil)}{k}.
\]
\end{definition}

Concatenation and zero-padding establish subadditivity (so the limit equals the infimum), coordinatewise monotonicity, the $\ell_1$-Lipschitz bound $|\bh(\br) - \bh(\br')| \le \|\br - \br'\|_1$, positive homogeneity $\bh(\lambda \br) = \lambda \bh(\br)$ for all $\lambda \ge 0$, and convexity of $\bh$ on $\R_{\ge 0}^m$. A coordinate not demanded by any receiver does not affect $\bh$: restrict it to a fixed word in a code for the larger rate, and ignore it in a code for the smaller rate.

\begin{theorem}[Groupcast local tests]
\label{thm:gc-local}
Let $\cH = ([m], \{(d(a), \Gamma_a)\}_{a=1}^L)$ be a groupcast instance and let $X_1, \dots, X_m$ be independent random variables taking values in arbitrary measurable spaces $(\cX_i, \mathcal{F}_i)$ with laws $P_1, \dots, P_m$. For each receiver $a \in [L]$, let $A_a(x_{d(a)}, x_{\Gamma_a}) \in \bits$ be a product-measurable Boolean test such that for some nonnegative vector $\br = (r_1, \dots, r_m) \in \R_{\ge 0}^m$ and every $a \in [L]$,
\begin{equation}\label{eq:gc-cap}
  P_{d(a)}\bigl\{x \in \cX_{d(a)} : A_a(x, u) = 1\bigr\} \le 2^{-r_{d(a)}} \qquad \text{for every neighbor tuple } u \in \prod_{j \in \Gamma_a} \cX_j.
\end{equation}
Then
\begin{equation}\label{eq:gc-bound}
  p := \Pr\bigl[\forall a \in [L],\ A_a(X_{d(a)}, X_{\Gamma_a}) = 1\bigr] \le 2^{-\bh(\br)}.
\end{equation}
More generally, if $\{A_{a, z}\}_{z \in \bits^s}$ satisfy~\eqref{eq:gc-cap} for each fixed $z \in \bits^s$ with the same demands $\br$, then
\begin{equation}\label{eq:gc-shared}
  \Pr\bigl[\exists z \in \bits^s\ \forall a \in [L],\ A_{a, z}(X_{d(a)}, X_{\Gamma_a}) = 1\bigr] \le \min\bigl\{1,\ 2^{s - \bh(\br)}\bigr\}.
\end{equation}
The same bounds hold with arbitrary shared randomness independent of $(X_1, \dots, X_m)$ by averaging.
\end{theorem}

\begin{proof}
Assume $p > 0$ and fix an integer $k \ge 1$. Repeat the experiment $k$ times independently, requiring all $L$ tests to pass in all $k$ copies. Independently for each source $i \in [m]$, draw a random codebook $\cC_i$ consisting of $2^{\ell_i}$ i.i.d.\ words from $P_i^{\otimes k}$, where
\[
  \ell_i := \max\bigl\{0,\ \lfloor k r_i - \log(2L) \rfloor\bigr\}.
\]
Fix any index tuple $\mathbf{j} = (j_1, \dots, j_m) \in \prod_{i=1}^m \bits^{\ell_i}$. The selected words $(\cC_1[j_1], \dots, \cC_m[j_m])$ have law $\prod_{i=1}^m P_i^{\otimes k}$, so they pass all $L$ tests in all $k$ copies with probability $p^k$.

Condition on the realization of the selected words $(\cC_1[j_1], \dots, \cC_m[j_m])$. All alternative codewords $\cC_i[j']$ ($j' \ne j_i$) remain independent draws from $P_i^{\otimes k}$. Fix any receiver $a \in [L]$ with demanded source $i = d(a)$. Because $i \notin \Gamma_a$, replacing $\cC_i[j_i]$ by any alternative codeword $\cC_i[j']$ ($j' \ne j_i$) leaves the neighbor words $(\cC_t[j_t])_{t \in \Gamma_a}$ untouched; hence by~\eqref{eq:gc-cap} and independence across the $k$ copies, $\cC_i[j']$ passes receiver $a$'s test in all $k$ copies with probability at most $2^{-k r_i}$. By a union bound over all $a \in [L]$ and all $2^{\ell_{d(a)}} - 1$ alternatives per receiver (counting zero alternatives when $\ell_{d(a)} = 0$), the conditional probability that \emph{any} receiver admits a passing alternative is at most
\[
  \sum_{a=1}^L \bigl(2^{\ell_{d(a)}} - 1\bigr)\,2^{-k r_{d(a)}} < \sum_{a=1}^L \frac{1}{2L} = \frac{1}{2}.
\]
Thus each index tuple $\mathbf{j}$ is \emph{uniquely passing} (all $L$ tests pass and no receiver admits a passing alternative) with probability at least $p^k / 2$.

By linearity of expectation, there exist fixed codebooks $(\cC_1, \dots, \cC_m)$ whose set $S \subseteq \prod_{i=1}^m \bits^{\ell_i}$ of uniquely passing index tuples has density $|S| / 2^{N_{\mathrm{tot}}} \ge p^k / 2$, where $N_{\mathrm{tot}} := \sum_{i=1}^m \ell_i$. Inside $S$, for every receiver $a \in [L]$, the index $j_{d(a)}$ is a deterministic function of $(j_t)_{t \in \Gamma_a}$: two tuples in $S$ agreeing on $\Gamma_a$ and differing at $d(a)$ would furnish a passing alternative for receiver $a$.

Draw $T := \lceil 2 p^{-k} (1 + N_{\mathrm{tot}} \ln 2) \rceil$ independent uniform XOR translates $S \oplus \bv_1, \dots, S \oplus \bv_T$ of $S$ in $\prod_{i=1}^m \bits^{\ell_i}$. Every point in $\prod_i \bits^{\ell_i}$ remains uncovered with probability $(1 - |S|/2^{N_{\mathrm{tot}}})^T \le \exp(-T p^k / 2) < 2^{-N_{\mathrm{tot}}}$, so by the union bound some fixed collection of $T$ translates covers $\prod_i \bits^{\ell_i}$. Broadcasting the index $t \in [T]$ of a translate containing the message tuple $\bw$ ($\lceil \log T \rceil$ bits) lets each receiver $a \in [L]$ shift its neighbor labels by $(\bv_t)_{\Gamma_a}$, decode within $S$, and undo $(\bv_t)_{d(a)}$ with zero error. Sending the at most $\lceil k r_i \rceil - \ell_i \le \log(2L) + 2$ remaining bits per source uncoded costs $O_{\cH}(1)$ bits, giving
\[
  c_{\cH}(\lceil k\br \rceil) \le \lceil \log T \rceil + O_{\cH}(1) = k \log(1/p) + O_{\cH, \br}(\log(k + 2)).
\]
Dividing by $k$ and letting $k \to \infty$ proves~\eqref{eq:gc-bound}. A union bound over $z \in \bits^s$ yields~\eqref{eq:gc-shared}.
\end{proof}

\begin{theorem}[Mutual information for groupcast]
\label{prop:borel-mi}
Let $X_1,\dots,X_m$ be independent random variables on standard Borel spaces, and let $Z$ be any common transcript on a standard Borel space, jointly distributed with $X=(X_1,\dots,X_m)$. Assume each source is demanded by at least one receiver. Then
\begin{equation}\label{eq:borel-mi}
 I(X;Z)\ \ge\ \bh\left(\left(\min_{a:\,d(a)=i} I(X_i;Z,X_{\Gamma_a})\right)_{i=1}^m\right).
\end{equation}
If some sources have no demand, one may put zero in those coordinates.
\end{theorem}

\begin{proof}
It suffices to prove the finite-information case; if the left side is infinite the inequality holds in the extended sense. Let $J=I(X;Z)$ and $J_a=I(X_{d(a)};Z,X_{\Gamma_a})\le J$, using independence and the chain rule. Put $V_a=(Z,X_{\Gamma_a})$, and let $L_a(x,v)$ be the density of $P_{X_i,V_a}$ relative to $P_{X_i}\otimes P_{V_a}$, where $i=d(a)$. For almost all $v$ under $P_{V_a}$, $\int L_a(x,v)\,dP_{X_i}(x)=1$; define $L_a=0$ on the exceptional slices so that the integral is at most one on every slice.

Draw $k$ independent copies of $(X,Z)$ and let $r_i=(\min_{a:\,d(a)=i}J_a-\epsilon)_+$, with $r_i=0$ if there is no demand. For any fixed transcript $z^k$, receiver $a$ with $r_i>0$ tests whether
\[
 \prod_{t=1}^k L_a(x_{i,t},(z_t,x_{\Gamma_a,t}))\ \ge\ 2^{kr_i}.
\]
For $r_i=0$ use the constant-accept test. Under the true law all tests pass with probability $1-o(1)$ as $k\to\infty$, by the law of large numbers for the local log-likelihood ratios. These ratios are integrable: finite relative entropy controls the positive part and $-u\log u$ is bounded on $[0,1]$ for the negative part. Moreover the true joint likelihood ratio relative to $P_X^{\otimes k}\otimes P_Z^{\otimes k}$ is at most $2^{k(J+\epsilon)}$ with probability $1-o(1)$ by the same argument.

Under that product law, condition on $z^k$. Each local acceptance probability on its demanded source has cap $2^{-kr_i}$ by Markov's inequality, for every fixed neighbor tuple. Theorem~\ref{thm:gc-local} bounds the probability that all tests pass by $2^{-k\bh(\mathbf r)}$, uniformly in $z^k$. Changing measure on the event where the joint likelihood ratio is bounded gives $1-o(1)\le 2^{k(J+\epsilon-\bh(\mathbf r))}$. Let $k\to\infty$ and then $\epsilon\downarrow0$.
\end{proof}

\subsection{A non-Shannon consequence}\label{sec:nonshannon}
Consider the $11$-message unicast instance of Sun and Jafar \cite[Theorem~1]{SJ15}. In their normalization the Shannon outer bound permits symmetric rate $2/5$, and the Zhang--Yeung inequality bounds the actual symmetric rate by $11/28$. Thus for unit source weights the Shannon relaxation permits broadcast cost $5/2$ while $\beta_{\mathcal H}(\mathbf 1)\ge28/11$.

This gives a linear information inequality for independent inputs that is not implied by the Shannon inequalities and independence. Take a subgradient $\mathbf w$ of $\beta_{\mathcal H}$ at the interior point $\mathbf 1$. Convexity, monotonicity, and positive homogeneity give $\mathbf w\ge0$, $\sum_i w_i=\beta_{\mathcal H}(\mathbf 1)$, and $\beta_{\mathcal H}(\mathbf r)\ge\mathbf w\cdot\mathbf r$ for all $\mathbf r\ge0$. By Theorem~\ref{prop:borel-mi},
\[
 I(X;Z)\ \ge\ \sum_i w_i\,I(X_i;Z,X_{\Gamma_i}).
\]
The Shannon-feasible polymatroid from \cite{SJ15}, rescaled to $H(X_i)=1$, satisfies independence, functional decoding, and $H(Z\mid X)=0$. It has $I(X_i;Z,X_{\Gamma_i})=1$ for every $i$ and $I(X;Z)=5/2$, so it violates the displayed inequality. This is a certificate of non-implication, not an example of a joint distribution violating the inequality. The coding bounds used for the certificate are prior work; the inequality applies also to transcripts without zero-error decoding.

\section{Separation for lossy index coding}
\label{sec:separation}

Let the sources have single-letter laws $P_i$ on standard Borel spaces $\mathcal X_i$, independent across sources and i.i.d. across time. Each source $i$ has a standard Borel reconstruction space $\widehat{\mathcal X}_i$ and a measurable nonnegative distortion $d_i$. Write
\[
 R_i(\Delta)=\inf_{P_{\widehat X_i\mid X_i}:\,\E d_i(X_i,\widehat X_i)\le\Delta}
                  I(X_i;\widehat X_i).
\]
Write $R_i(\Delta_i+):=\lim_{h\downarrow0}R_i(\Delta_i+h)$ and assume each such limit is finite. Also assume that for some reference letter $a_i$ one has $\E[d_i(X_i,a_i)^2]<\infty$. For expected distortion, codes of blocklength $M$ must achieve $\limsup_M \E M^{-1}\sum_t d_i(X_{i,t},\widehat X_{a,t})\le\Delta_i$ for each receiver $a$ demanding $i$. For excess distortion require that for each $\epsilon>0$, all receivers achieve block distortion at most $\Delta_i+\epsilon$ simultaneously with probability tending to one. The receiver sees the broadcast and the full length-$M$ source blocks in $\Gamma_a$.

\begin{theorem}[Lossy separation]
\label{thm:separation}
Under the above hypotheses, the infimum of achievable fixed-length broadcast rates for either criterion is
\begin{equation}\label{eq:lossy-sep}
        R^* = \bh\left((R_i(\Delta_i+))_{i=1}^m\right).
\end{equation}
Separate point-to-point quantization followed by a zero-error groupcast index code attains the infimum asymptotically. In particular, for independent $\mathcal N(0,\sigma_i^2)$ sources under squared error with $\Delta_i>0$, substitute $R_i(\Delta_i)=\frac12\log^+(\sigma_i^2/\Delta_i)$ in~\eqref{eq:lossy-sep}.
\end{theorem}

\begin{proof}
\emph{Achievability.} For each source, fix a test channel of mean distortion at most $\Delta_i+\eta$ and mutual information $I_i\le R_i(\Delta_i+)+\eta$. For a source and reconstruction block, declare a pair good when its mean distortion is at most $\Delta_i+2\eta$ and its average joint information density is at most $I_i+\eta$. Under the product of the single-letter joint law the good event has probability $1-o(1)$ by the law of large numbers. Except on $o(1)$ of source blocks, the good conditional probability is at least $1/2$. For those blocks, a reconstruction drawn independently from its marginal product law is good with probability at least $2^{-M(I_i+\eta)}/2$ by changing measure. Drawing $\lceil 2^{M(I_i+2\eta)}\rceil$ such reconstructions thus gives a deterministic finite codebook with covering failure probability $o(1)$ after averaging. If no good reconstruction exists, the encoder explicitly chooses the all-reference reconstruction. Its contribution to expected block distortion is $o(1)$ by Cauchy--Schwarz and the uniform second moment bound on the reference block distortion. This gives deterministic quantizers of rate at most $R_i(\Delta_i+)+3\eta+o(1)$ satisfying both criteria with slack $2\eta+o(1)$.

A receiver can quantize each raw block in its side information using the same known quantizers. Therefore the sender can broadcast the quantizer indices using a zero-error index code, independent of their distribution. Pad the indices to the ceiling of a fixed rate vector just above $((R_i(\Delta_i+)+3\eta)_i)$. The definition and continuity of $\bh$, followed by $\eta\downarrow0$, give~\eqref{eq:lossy-sep}.

\emph{Converse.} With $Z$ the broadcast, for a receiver $a$ demanding source $i$, data processing and the memoryless source give
\[
 I(X_i^M;Z,X_{\Gamma_a}^M)
 \ge I(X_i^M;\widehat X_a^M)
 \ge \sum_{t=1}^M I(X_{i,t};\widehat X_{a,t})
 \ge M R_i\left(\frac1M\sum_t \E d_i(X_{i,t},\widehat X_{a,t})\right).
\]
The middle inequality follows by the mutual information chain rule and independence of the $X_{i,t}$. The last uses convexity of $R_i$. Apply Theorem~\ref{prop:borel-mi} to the independent blocks and bound $I(X^M;Z)$ by the message length. Taking the limit from distortion targets just above $\Delta_i$ gives the stated right limits. They equal the values $R_i(\Delta_i)$ in the interior of the finite domain by convexity, and at all finite values for finite alphabets by compactness or for Gaussian squared error by its explicit formula.

For excess distortion with slack $\epsilon$, append a single bit indicating whether all receivers meet their distortion targets with that slack. It can be computed from the source blocks, the broadcast and the fixed decoders; independent decoding coins can first be fixed by averaging the joint success probability. On failure the modified receivers output their reference letters; their expected distortion is at most $\Delta_i+\epsilon+o(1)$ by Cauchy--Schwarz. Randomized encoders are allowed; independent shared randomness can be put in $Z$ without increasing the mutual-information cost beyond the broadcast length. Thus the expected-distortion converse also applies here.
\end{proof}

\section{Strong converse exponents}
\label{sec:strong}

Below the optimal rate, the probability that all receivers succeed decays exponentially. We determine the exponent for uniform messages with list decoding, for finite-alphabet sources with excess distortion, and for Gaussian sources under squared error. Codes may be nonlinear and randomized.

\subsection{Uniform messages with list decoding}

Consider a blocklength-$k$ groupcast index code on $\cH = ([m], \{(d(a), \Gamma_a)\}_{a=1}^L)$ for independent uniform messages $X_i \sim \Unif(\bits^{\lceil k r_i \rceil})$ with broadcast rate $R \ge 0$ (broadcast $Z \in \bits^{\lfloor kR \rfloor}$) and list-decoding rates $\bl = (\ell_1, \dots, \ell_m) \in \R_{\ge 0}^m$, where receiver $a \in [L]$ outputs a list $g_a(Z, X_{\Gamma_a}) \subseteq \bits^{\lceil k r_{d(a)} \rceil}$ of size at most $\lfloor 2^{k \ell_{d(a)}} \rfloor$. Let $P_{\mathrm{succ}}^{(k)}(\cH, \br, \bl, R)$ be the maximum probability that $X_{d(a)} \in g_a(Z, X_{\Gamma_a})$ simultaneously for all $a \in [L]$.

\begin{theorem}[Strong converse for lossless index coding]
\label{thm:sc-lossless}
For every groupcast instance $\cH$, every $\br, \bl \in \R_{\ge 0}^m$, every $R \ge 0$, and every blocklength $k \ge 1$,
\begin{equation}\label{eq:sc-finite}
  P_{\mathrm{succ}}^{(k)}(\cH, \br, \bl, R) \le \min\Bigl\{1,\ 2^{\lfloor kR \rfloor - k \bh((\br - \bl)_+)}\Bigr\},
\end{equation}
and the strong-converse exponent is
\begin{equation}\label{eq:sc-exact}
  \lim_{k \to \infty} -\frac{1}{k}\log P_{\mathrm{succ}}^{(k)}(\cH, \br, \bl, R)
  = \Bigl[\bh\bigl((\br - \bl)_+\bigr) - R\Bigr]_+.
\end{equation}
In particular (setting $\bl = \mathbf{0}$), any sequence of codes with joint success probability $2^{-o(k)}$ must satisfy $R \ge \bh(\br)$. For vanishing error and unicast instances this is the theorem of Langberg and Effros that $\varepsilon$-error feasibility implies zero-error feasibility \cite[Theorem~2]{LE11}.
\end{theorem}

\begin{proof}
\emph{Converse.} For each fixed $z \in \bits^{\lfloor kR \rfloor}$ and neighbor tuple $u$, the local test $A_{a, z}(x, u) := \ind\{x \in g_a(z, u)\}$ has uniform probability at most $\min\{1, 2^{k\ell_{d(a)} - \lceil k r_{d(a)} \rceil}\} \le 2^{-k(r_{d(a)} - \ell_{d(a)})_+}$. Applying Theorem~\ref{thm:gc-local} (Equation~\eqref{eq:gc-shared}) and positive homogeneity of $\bh$ immediately gives~\eqref{eq:sc-finite}.

\emph{Achievability.} Partition each message space $\bits^{\lceil k r_i \rceil}$ by its first $b_i=(\lceil k r_i \rceil-\lfloor k\ell_i\rfloor)_+$ bits. The bins have size at most $\lfloor 2^{k\ell_i}\rfloor$, and $b_i=k(r_i-\ell_i)_++O(1)$. A zero-error groupcast index code for the bin indices uses $c_{\cH}(\mathbf b)=k\bh((\br - \bl)_+) + o(k)$ bits. Keep the $2^{\lfloor kR \rfloor}$ heaviest broadcast equivalence classes (or all classes if fewer), sending their $\lfloor kR \rfloor$-bit ordinal number; on a kept class, every receiver decodes its bin index with zero error and outputs the entire bin as its list. The fraction of uniform message tuples falling in the $2^{\lfloor kR \rfloor}$ heaviest classes is at least $\min\{1, 2^{\lfloor kR \rfloor - c_{\cH}(\mathbf b)}\} = 2^{-k[\bh((\br - \bl)_+) - R]_+ - o(k)}$.
\end{proof}

\subsection{Finite-alphabet sources}

Now let $X_1, \dots, X_m \sim \prod_{i=1}^m P_i$ be independent discrete memoryless sources on finite alphabets $\cX_1, \dots, \cX_m$ (assuming full support $\supp(P_i) = \cX_i$ without loss of generality), with finite reconstruction alphabets $\hat{\cX}_i$, arbitrary distortion measures $d_i : \cX_i \times \hat{\cX}_i \to [0, \infty)$, target distortions $\Delta_i \ge \Delta_{i, \min}(P_i)$, and list-decoding rates $\bl = (\ell_1, \dots, \ell_m) \ge \mathbf{0}$. At blocklength $M$, receiver $a \in [L]$ outputs a list $\mathcal{L}_a = g_a(Z, X_{\Gamma_a}^M) \subseteq \hat{\cX}_{d(a)}^M$ of size at most $\lfloor 2^{M \ell_{d(a)}} \rfloor$, and succeeds if there exists $\hat{x}^M \in \mathcal{L}_a$ with $\frac{1}{M}\sum_{t=1}^M d_{d(a)}(X_{d(a), t}, \hat{x}_t) \le \Delta_{d(a)}$. Let $P_{\mathrm{succ}}^{(M)}(R)$ be the maximum probability that all $L$ receivers succeed simultaneously. For any probability distribution $Q_i$ on $\cX_i$, write $R_i(Q_i, \Delta_i) := +\infty$ if $\Delta_i < \Delta_{i, \min}(Q_i) := \sum_x Q_i(x)\min_{\hat{x}} d_i(x, \hat{x})$.

\begin{theorem}[Exponent for finite alphabets]
\label{thm:sc-finite-lossy}
For every groupcast instance $\cH$, finite-alphabet product source $\bP = (P_1, \dots, P_m)$, distortions $(d_i, \Delta_i)$ with $\Delta_i \ge \Delta_{i, \min}(P_i)$, list-decoding rates $\bl \ge \mathbf{0}$, and broadcast rate $R \ge 0$,
\begin{equation}\label{eq:sc-lossy-finite}
  \lim_{M \to \infty} -\frac{1}{M}\log P_{\mathrm{succ}}^{(M)}(R)
  = \min_{\bQ = (Q_1, \dots, Q_m)}\left\{\sum_{i=1}^m \DKL(Q_i \| P_i) + \Bigl[\bh\bigl(((R_i(Q_i, \Delta_i) - \ell_i)_+)_i\bigr) - R\Bigr]_+\right\},
\end{equation}
where the minimum ranges over probability distributions $Q_i$ on $\cX_i$ with $\Delta_{i, \min}(Q_i) \le \Delta_i$.
\end{theorem}

\begin{proof}
\emph{Converse.} Condition on the empirical type tuple $\bQ = (Q_1, \dots, Q_m)$ of $(X_1^M, \dots, X_m^M)$. There are at most $(M+1)^{\sum_i |\cX_i|} = \poly(M)$ type tuples, the conditioning event has probability at most $2^{-M\sum_i \DKL(Q_i \| P_i)}$, and conditioned on $\bQ$ the blocks $X_1^M, \dots, X_m^M$ remain mutually independent and uniform on their type classes $T_{Q_i}$ (where $|T_{Q_i}| \ge (M+1)^{-|\cX_i|} 2^{M H(Q_i)}$).

Fix a type tuple $\bQ$, a broadcast word $z \in \bits^{\lfloor MR \rfloor}$, a receiver $a \in [L]$ ($i = d(a)$), and neighbor blocks $x_{\Gamma_a}^M$, fixing the list $\mathcal{L}_a$ of at most $2^{M \ell_i}$ codewords $\hat{x}^M \in \hat{\cX}_i^M$. For any single fixed codeword $\hat{x}^M$ and any joint empirical type $V_i(x, \hat{x})$ with marginal $V_{X} = Q_i$ and $\E_{V_i}[d_i(X, \hat{X})] \le \Delta_i$, the number of sequences $x_i^M \in T_{Q_i}$ having joint type $V_i$ with $\hat{x}^M$ is at most $2^{M H_{V_i}(X \mid \hat{X})}$, so dividing by $|T_{Q_i}|$ gives conditional probability at most $(M+1)^{|\cX_i|} 2^{-M I_{V_i}(X; \hat{X})} \le (M+1)^{|\cX_i|} 2^{-M R_i(Q_i, \Delta_i)}$. Summing over at most $(M+1)^{|\cX_i||\hat{\cX}_i|}$ feasible joint types and at most $2^{M \ell_i}$ list elements gives a local acceptance probability cap of
\[
  \min\Bigl\{1,\ (M+1)^{|\cX_i|(|\hat{\cX}_i|+1)} 2^{-M(R_i(Q_i, \Delta_i) - \ell_i)_+}\Bigr\}
  = 2^{-M(R_i(Q_i, \Delta_i) - \ell_i)_+ + O(\log M)}.
\]
(If $\Delta_i < \Delta_{i, \min}(Q_i)$, no feasible joint type exists and the probability is $0$.) Applying Theorem~\ref{thm:gc-local} (Equation~\eqref{eq:gc-shared}), positive homogeneity, and the Lipschitz bound of $\bh$, conditional success given $\bQ$ is at most $2^{-M[\bh(((R_i(Q_i, \Delta_i) - \ell_i)_+)_i) - R]_+ + O(\log M)}$. Summing over all $\poly(M)$ type tuples yields the lower bound on $-\frac{1}{M}\log P_{\mathrm{succ}}^{(M)}(R)$.

\emph{Achievability.} Let $\bQ^* = (Q_1^*, \dots, Q_m^*)$ attain the minimum in~\eqref{eq:sc-lossy-finite} (existence follows by compactness of feasible $\bQ$, lower semicontinuity of $R_i(\cdot, \Delta_i)$ and $\DKL(\cdot \| P_i)$, and continuity/monotonicity of $\bh$), with optimal test channels $W_i^*(\hat{x} \mid x)$ achieving $I_{Q_i^* W_i^*}(X; \hat{X}) = R_i(Q_i^*, \Delta_i)$ and $\E_{Q_i^* W_i^*}[d_i] \le \Delta_i$. Fix any $\delta > 0$. For each $i$, if $\Delta_i > \Delta_{i, \min}(Q_i^*)$, mix in a small fraction $\eta > 0$ of a zero-excess channel (mapping each $x$ to a minimizer $\hat{x}_x^*$ of $d_i(x, \cdot)$) to achieve strict inequality $\E[d_i] < \Delta_i$ while increasing $I(X; \hat{X})$ by at most $\delta$; if $\Delta_i = \Delta_{i,\min}(Q_i^*)$ and there exists a source letter with minimum distortion strictly below $\Delta_i$, mix the joint law with a point mass on such a minimizing pair to obtain the required slack. If there is no such letter, all pairs in the support of the feasible joint law have distortion exactly $\Delta_i$, so round only within that support. In each case, for all sufficiently large $M$ we approximate $V_i^* = Q_i^* W_i^*$ by a denominator-$M$ joint type $V_i^{(M)}$ with source marginal $Q_i^{(M)}$ satisfying $\E_{V_i^{(M)}}[d_i] \le \Delta_i$, $\DKL(Q_i^{(M)} \| P_i) \le \DKL(Q_i^* \| P_i) + \delta$, and $I_{V_i^{(M)}}(X; \hat{X}) \le R_i(Q_i^*, \Delta_i) + 2\delta$.

By the standard random type-covering lemma (a uniform sequence in the reconstruction type class hits a fixed $x_i^M \in T_{Q_i^{(M)}}$ at joint type $V_i^{(M)}$ with probability $\ge \poly(M)^{-1} 2^{-M I_{V_i^{(M)}}(X; \hat{X})}$, so $\poly(M) 2^{M I_{V_i^{(M)}}}$ random codewords cover all of $T_{Q_i^{(M)}}$), cover $T_{Q_i^{(M)}}$ by $2^{M(R_i(Q_i^*, \Delta_i) + 3\delta)}$ codewords, partition the covering codebook into $2^{M((R_i(Q_i^*, \Delta_i) - \ell_i)_+ + 3\delta)}$ bins of size at most $2^{M \ell_i}$, and assign each $x_i^M \in T_{Q_i^{(M)}}$ its bin index. Apply an optimal zero-error lossless groupcast index code for $\cH$ to the bin indices and retain the $2^{\lfloor MR \rfloor}$ heaviest broadcast classes conditioned on $\prod_i T_{Q_i^{(M)}}$. Multiplying the type-tuple probability $2^{-M\sum_i \DKL(Q_i^{(M)} \| P_i) - O(\log M)}$ by the conditional success probability $2^{-M[\bh(((R_i(Q_i^*, \Delta_i) - \ell_i)_+ + 3\delta)_i) - R]_+ - o(M)}$ and letting $\delta \downarrow 0$ matches~\eqref{eq:sc-lossy-finite}.
\end{proof}

\subsection{Gaussian sources}

We now determine the strong-converse exponent for continuous \emph{independent Gaussian sources} $X_i \sim \cN(0, \sigma_i^2)$ ($\sigma_i > 0$) under squared-error distortion $d_i(x, \hat{x}) = (x - \hat{x})^2$, target distortions $\Delta_i > 0$, and list-decoding rates $\bl = (\ell_1, \dots, \ell_m) \ge \mathbf{0}$. Let $P_{\mathrm{succ}}^{(M)}(R)$ be the supremal probability that all $L$ receivers simultaneously output a list $\mathcal{L}_a \subseteq \R^M$ of size at most $\lfloor 2^{M \ell_{d(a)}} \rfloor$ containing some $\hat{x}^M$ with $\frac{1}{M}\|X_{d(a)}^M - \hat{x}^M\|_2^2 \le \Delta_{d(a)}$.

Write $\DKL_{\mathrm{G}}(u \| \sigma^2) := \DKL(\cN(0, u) \| \cN(0, \sigma^2)) = \frac{1}{2\ln 2}\bigl(\frac{u}{\sigma^2} - 1 - \ln\frac{u}{\sigma^2}\bigr)$ for $u > 0$. We first record three elementary bounds.

\begin{lemma}[Spherical caps and the $\chi^2$ density]
\label{lem:sphere}
Let $\sigma_{M-1}$ denote the normalized surface measure on the unit sphere $S^{M-1} \subset \R^M$, and let $A_M(\theta) := \sigma_{M-1}\{v \in S^{M-1} : \angle(v, e_1) \le \theta\}$ be the measure of a spherical cap of half-angle $\theta \in (0, \pi/2]$.
\begin{enumerate}
  \item For $M \ge 2$ and $0<\theta\le\pi/2$,
  \[
    \frac{\theta}{\pi e M}(\sin\theta)^{M-2} \le A_M(\theta) \le \frac{\pi}{2}\sqrt{M}\,(\sin\theta)^{M-2}.
  \]
  \item For any sphere $S(r) = \{x \in \R^M : \|x\|_2 = r\}$, any $\rho \in (0, r)$, and any center $\hat{x} \in \R^M$, the intersection $S(r) \cap B(\hat{x}, \rho)$ is contained in a spherical cap of half-angle $\theta = \arcsin(\rho/r) \in (0, \pi/2)$, with equality when $\|\hat{x}\|_2 = \sqrt{r^2 - \rho^2}$.
  \item For every $M \ge 3$ and every $u > 0$, the probability density $p_M(u)$ of $U := \|Z^M\|_2^2 / M$ for $Z^M \sim \cN(0, I_M)$ satisfies
  \[
    p_M(u) \le \sqrt{M}\,e^{-u}\,\exp\!\left(-\frac{M - 2}{2}(u - 1 - \ln u)\right).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i)} The cap fraction is the integral of $\sin^{M-2}\phi$ on $[0,\theta]$ divided by its integral on $[0,\pi]$. The numerator is at most $(\pi/2)(\sin\theta)^{M-2}$. For the denominator, put $t=\pi/2-\phi$ and use the cosine bound $\cos t\ge1-t^2/2$ and Bernoulli's inequality:
\[
  \int_0^\pi \sin^{M-2}\phi\,d\phi
  = 2\int_0^{\pi/2} \cos^{M-2} t\,dt
  \ge 2\int_0^{1/\sqrt{M}} \Bigl(1 - \frac{t^2}{2}\Bigr)^{M-2} dt
  \ge \frac{2}{\sqrt{M}}\Bigl(1 - \frac{1}{2M}\Bigr)^M
  \ge \frac{1}{\sqrt{M}}.
\]
For the lower bound, $\int_0^\pi \sin^{M-2}\phi\,d\phi \le \pi$, and concavity of $\sin$ on $[0, \pi/2]$ gives $\sin((1 - 1/M)\theta) \ge (1 - 1/M)\sin\theta$, so integrating over $[(1 - 1/M)\theta, \theta]$ yields $\int_0^\theta \sin^{M-2}\phi\,d\phi \ge \frac{\theta}{M}(1 - 1/M)^{M-2}(\sin\theta)^{M-2} \ge \frac{\theta}{eM}(\sin\theta)^{M-2}$.

\emph{(ii)} For $x \in S(r)$ and $\rho < r$, $\|x - \hat{x}\|_2^2 \le \rho^2$ rearranges to $2\langle x, \hat{x} \rangle \ge r^2 + \|\hat{x}\|_2^2 - \rho^2 > 0$. In particular $\hat{x} \ne 0$, and by the AM--GM inequality the angle $\phi$ between $x$ and $\hat{x}$ satisfies
\[
  \cos\phi = \frac{\langle x, \hat{x} \rangle}{r\|\hat{x}\|_2}
  \ge \frac{1}{2}\left(\frac{r^2 - \rho^2}{r\|\hat{x}\|_2} + \frac{\|\hat{x}\|_2}{r}\right)
  \ge \sqrt{1 - \frac{\rho^2}{r^2}} = \cos\theta,
\]
with equality at $\|\hat{x}\|_2 = \sqrt{r^2 - \rho^2}$, proving $\phi \le \theta = \arcsin(\rho/r)$.

\emph{(iii)} Since $M U \sim \chi^2_M$, $p_M(u) = \frac{(M/2)^{M/2}}{\Gamma(M/2)} u^{M/2 - 1} e^{-Mu/2}$. Using $(M/2 - 1)\ln u - \frac{M}{2}u = -\frac{M-2}{2}(u - 1 - \ln u) - u - \frac{M-2}{2}$ and Stirling's lower bound $\Gamma(z) \ge \sqrt{2\pi}\,z^{z-1/2} e^{-z}$ at $z = M/2 \ge 3/2$ gives
\[
  \frac{(M/2)^{M/2}}{\Gamma(M/2)} e^{-(M-2)/2} \le \frac{e}{2\sqrt{\pi}}\sqrt{M} < \sqrt{M}. \qedhere
\]
\end{proof}

\begin{theorem}[Gaussian exponent]
\label{thm:sc-gauss}
For every groupcast instance $\cH = ([m], \{(d(a), \Gamma_a)\}_{a=1}^L)$, independent Gaussian sources $X_i \sim \cN(0, \sigma_i^2)$ ($\sigma_i > 0$), target squared-error distortions $\Delta_i > 0$, list-decoding rates $\bl = (\ell_1, \dots, \ell_m) \ge \mathbf{0}$, and broadcast rate $R \ge 0$,
\begin{equation}\label{eq:sc-gauss}
  \lim_{M \to \infty} -\frac{1}{M}\log P_{\mathrm{succ}}^{(M)}(R)
  = \inf_{\bu\in(0,\infty)^m}
    \left\{\sum_{i=1}^m D_{\mathrm{G}}(u_i \| \sigma_i^2)
      + \bigl[\bh(\mathbf r(\bu))-R\bigr]_+\right\},
\end{equation}
where $r_i(\bu):=(\frac12\log^+(u_i/\Delta_i)-\ell_i)_+$.
\end{theorem}

\begin{proof}
Let $F(\bu)$ denote the expression inside the infimum in~\eqref{eq:sc-gauss}, and set $E^* := \inf_{\bu \in (0, \infty)^m} F(\bu)$.

\emph{Converse.} Write each source block in polar coordinates $X_i^M = \sqrt{M u_i}\,\Theta_i$, where $u_i := \frac{1}{M}\|X_i^M\|_2^2$ and $\Theta_i := X_i^M / \|X_i^M\|_2 \sim \Unif(S^{M-1})$ are mutually independent across $i$ and independent of $\bu = (u_1, \dots, u_m)$. Condition on any fixed realization $\bu \in (0, \infty)^m$. For any fixed broadcast $z \in \bits^{\lfloor MR \rfloor}$, receiver $a \in [L]$ ($i = d(a)$), and neighbor blocks $x_{\Gamma_a}^M$, the list $\mathcal{L}_a$ contains at most $2^{M \ell_i}$ centers in $\R^M$. By Lemma~\ref{lem:sphere}(i)--(ii), when $u_i > \Delta_i$ each ball $B(\hat{x}^M, \sqrt{M\Delta_i})$ covers a fraction at most $\frac{\pi}{2}\sqrt{M}\,(\Delta_i / u_i)^{(M-2)/2}$ of the sphere $S(\sqrt{M u_i})$, so by a union bound over the list the conditional local success probability is at most
\[
  \min\Bigl\{1,\ \tfrac{\pi}{2}\sqrt{M}\,2^{M \ell_i - \frac{M-2}{2}\log^+(u_i/\Delta_i)}\Bigr\}
  \le \tfrac{\pi}{2}\sqrt{M}\,2^{-(M-2)\bigl(\frac{1}{2}\log^+(u_i/\Delta_i) - \frac{M}{M-2}\ell_i\bigr)_+}.
\]
Applying Theorem~\ref{thm:gc-local} (Equation~\eqref{eq:gc-shared}) to the independent uniform sphere variables $\Theta_1, \dots, \Theta_m$, together with positive homogeneity and the $\ell_1$-Lipschitz bound of $\bh$ (which shifts the exponent by at most $\frac{2}{M-2}\sum_i \ell_i = O(1/M)$), yields for all $M \ge 3$:
\[
  \Pr\bigl[\text{all } L \text{ succeed} \mid \bu\bigr]
  \le \Bigl(\tfrac{\pi}{2}\sqrt{M}\Bigr)^m 2^{2R + 2\sum_i \ell_i}
      \cdot 2^{-(M-2)\bigl[\bh\bigl(((\frac{1}{2}\log^+(u_i/\Delta_i) - \ell_i)_+)_i\bigr) - R\bigr]_+}.
\]
Now integrate against the joint density $\prod_{i=1}^m \frac{1}{\sigma_i^2} p_M(u_i / \sigma_i^2)$ using the uniform envelope of Lemma~\ref{lem:sphere}(iii) (note $\exp(-\frac{M-2}{2}(v - 1 - \ln v)) = 2^{-(M-2)\DKL_{\mathrm{G}}(\sigma_i^2 v \| \sigma_i^2)}$):
\begin{align*}
  P_{\mathrm{succ}}^{(M)}(R)
  &\le C_0 M^m \int_{(0, \infty)^m} \left(\prod_{i=1}^m e^{-v_i}\right) 2^{-(M-2) F(\sigma_1^2 v_1, \dots, \sigma_m^2 v_m)}\,dv_1 \cdots dv_m \\
  &\le C_0 M^m\,2^{-(M-2)E^*} \int_{(0, \infty)^m} \prod_{i=1}^m e^{-v_i}\,dv_1 \cdots dv_m
  = C_0 M^m\,2^{-(M-2)E^*},
\end{align*}
Here $C_0=(\pi/2)^m 2^{2R+2\sum_i\ell_i}$ is independent of $M$. The resulting lower limit for the exponent is at least $E^*$.

\emph{Achievability.} Fix any $\bu \in (0, \infty)^m$ and any small $\delta \in (0, 1/4)$ satisfying $(1+\delta)u_i \le \Delta_i$ whenever $u_i < \Delta_i$, and $\rho_i := \sqrt{\Delta_i} - 2\delta\sqrt{u_i} > 0$ whenever $u_i \ge \Delta_i$. Define the thin spherical shell $\cS_i := \{x \in \R^M : u_i \le \frac{1}{M}\|x\|_2^2 \le (1 + \delta) u_i\}$. By exact $\chi^2$ density asymptotics on $[u_i/\sigma_i^2, (1+\delta)u_i/\sigma_i^2]$,
\[
  \Pr\bigl[\forall i \in [m],\ X_i^M \in \cS_i\bigr]
  \ge 2^{-M\sum_{i=1}^m \DKL_{\mathrm{G}}(u_i \| \sigma_i^2) - M \cdot O_{\bu,\boldsymbol{\sigma}}(\delta) - o(M)}.
\]
For each $i \in [m]$, cover $\cS_i$ by Euclidean balls of radius $\sqrt{M\Delta_i}$:
\begin{itemize}
  \item If $u_i < \Delta_i$, then $(1+\delta)u_i \le \Delta_i$, so the single ball $B(0^M, \sqrt{M\Delta_i})$ covers all of $\cS_i$ (rate $0$).
  \item If $u_i \ge \Delta_i$, set $\tilde{s}_i := \sqrt{(1+\delta)u_i} > \sqrt{\Delta_i} > \rho_i > 0$. Radial projection $x \mapsto \frac{\sqrt{M}\tilde{s}_i}{\|x\|_2} x$ maps every $x \in \cS_i$ onto the sphere $S(\sqrt{M}\tilde{s}_i)$ while moving it by at most $\sqrt{M}(\tilde{s}_i - \sqrt{u_i}) \le \delta\sqrt{M u_i}$. Fix a $\delta\sqrt{M u_i}$-net $\cN_i$ of $S(\sqrt{M}\tilde{s}_i)$ of size at most $(6\tilde{s}_i / (\delta\sqrt{u_i}))^M = C_{\delta}^M$. Drawing $K_i$ independent uniform centers on the sphere of radius $\sqrt{M(\tilde{s}_i^2 - \rho_i^2)}$, Lemma~\ref{lem:sphere}(i)--(ii) guarantees that each fixed net point is covered within distance $\sqrt{M}\rho_i$ with probability $q_i \ge c_{\bu,\bD,\delta} M^{-1} (\rho_i / \tilde{s}_i)^{M-2}$. Choosing $K_i := \lceil (M \ln C_\delta + 1) / q_i \rceil = 2^{M(\frac{1}{2}\log(\tilde{s}_i^2 / \rho_i^2) + o(1))}$ makes $|\cN_i|(1 - q_i)^{K_i} < 1$, yielding a deterministic cover of $\cN_i$ at radius $\sqrt{M}\rho_i$ and hence (by the triangle inequality) of $\cS_i$ at radius $\sqrt{M}(\rho_i + 2\delta\sqrt{u_i}) = \sqrt{M\Delta_i}$.
\end{itemize}
Partition each covering codebook of size $K_i$ into $2^{M((\frac{1}{2}\log^+(u_i/\Delta_i) - \ell_i)_+ + O_{\bu,\bD}(\delta) + o(1))}$ bins of size at most $2^{M\ell_i}$, apply an optimal zero-error groupcast index code to the bin indices, and retain the $2^{\lfloor MR \rfloor}$ heaviest broadcast classes conditioned on $\prod_i \cS_i$. Multiplying $\Pr[\prod_i \cS_i]$ by the conditional success probability and letting $\delta \downarrow 0$ gives $\limsup_{M \to \infty} -\frac{1}{M}\log P_{\mathrm{succ}}^{(M)}(R) \le F(\bu)$. Taking the infimum over $\bu$ completes the proof.
\end{proof}

In the point-to-point case ($m=1$, $\bh(r)=r$, $\ell=0$) the infimum is attained at $u=\Delta2^{2R}$ for $0\le R<\frac12\log(\sigma^2/\Delta)$, so the exponent is $\DKL_{\mathrm{G}}(\Delta2^{2R}\|\sigma^2)$. Compare the Gaussian error exponent above the rate-distortion function \cite{IK00}, where the relevant variance exceeds $\sigma^2$. Here it is below $\sigma^2$. Several receivers can produce a regime with no single-source analogue. Write $\gn(D)=m-\bd(\bone)$, which by the duality between index coding, locally recoverable storage and guessing games is the asymptotic guessing number of $D$ \cite{maz,sd,AK15}.

\begin{corollary}[An affine regime]
\label{cor:gauss-phase}
Let $D$ be any vertex-transitive directed graph on $[m]$ with guessing number $\gn(D) = m - \bd(\bone)$. Let $X_1, \dots, X_m \sim \cN(0, \sigma^2)$ be i.i.d.\ with identical squared-error target $\Delta \in (0, \sigma^2)$, unique decoding ($\bl = \mathbf{0}$), and broadcast rate $0 \le R < R^* := \frac{1}{2}\bd(\bone)\log(\sigma^2/\Delta)$. Define the critical variance and critical rate
\[
  u_{\mathrm{crit}} := \sigma^2 \frac{\gn(D)}{m} = \sigma^2\left(1 - \frac{\bd(\bone)}{m}\right),
  \qquad
  R_{\mathrm{crit}} := \frac{1}{2}\bd(\bone)\log\!\left(\max\{1,u_{\mathrm{crit}}/\Delta\}\right).
\]
Then the exponent $E_{\mathrm{Gauss}}(D, R) := \lim_{M\to\infty}-\frac{1}{M}\log P_{\mathrm{succ}}^{(M)}(R)$ is as follows.
\begin{enumerate}
  \item If $R_{\mathrm{crit}} \le R < R^*$, then
  \[
    E_{\mathrm{Gauss}}(D, R) = m\,\DKL_{\mathrm{G}}\!\left(\Delta\,2^{2R/\bd(\bone)} \,\big\|\, \sigma^2\right).
  \]
  \item If $0 \le R < R_{\mathrm{crit}}$, a range that is nonempty when $\Delta < \sigma^2 \gn(D)/m$, then
  \[
    E_{\mathrm{Gauss}}(D, R) = m\,\DKL_{\mathrm{G}}(u_{\mathrm{crit}} \| \sigma^2) + R_{\mathrm{crit}} - R.
  \]
\end{enumerate}
\end{corollary}

\begin{proof}
Since $\Delta < \sigma^2$, $\DKL_{\mathrm{G}}(u \| \sigma^2)$ is strictly decreasing on $(0, \Delta]$ while $\log^+(u/\Delta) = 0$ there, so we may restrict the infimum in~\eqref{eq:sc-gauss} to $\bu \in [\Delta, \infty)^m$. Reparameterize via $r_i := \frac{1}{2}\log(u_i / \Delta) \ge 0$ (so $u_i = \Delta 2^{2r_i}$), and set $g(r) := \DKL_{\mathrm{G}}(\Delta 2^{2r} \| \sigma^2)$. Direct differentiation gives $g'(r) = \frac{\Delta}{\sigma^2} 2^{2r} - 1$ and $g''(r) = 2\ln 2 \cdot \frac{\Delta}{\sigma^2} 2^{2r} > 0$, so $g$ is strictly convex on $[0, \infty)$.

For any $\br \in \R_{\ge 0}^m$, let $\bar{r} := \frac{1}{m}\sum_{i=1}^m r_i$. By convexity of $g$, and by $\Aut(D)$-symmetrization, convexity, and positive homogeneity of $\bd$,
\[
  \sum_{i=1}^m g(r_i) + \bigl[\bd(\br) - R\bigr]_+
  \ge m\,g(\bar{r}) + \bigl[\bar{r}\,\bd(\bone) - R\bigr]_+ =: h(\bar{r}),
\]
with equality when $r_1 = \dots = r_m = \bar{r}$. The convex function $h(\bar{r})$ has derivative
\[
  h'(\bar{r}) = \begin{cases}
    m\bigl(\frac{\Delta}{\sigma^2} 2^{2\bar{r}} - 1\bigr) & \text{if } \bar{r} < R/\bd(\bone), \\[4pt]
    m\bigl(\frac{\Delta}{\sigma^2} 2^{2\bar{r}} - 1\bigr) + \bd(\bone) & \text{if } \bar{r} > R/\bd(\bone).
  \end{cases}
\]
On $[0, R/\bd(\bone))$, since $R < R^*$, $\frac{\Delta}{\sigma^2} 2^{2\bar{r}} < 1$, so $h'(\bar{r}) < 0$. A zero of $h'$ in $(R/\bd(\bone), \infty)$ requires $\Delta 2^{2\bar{r}} = \sigma^2(1 - \bd(\bone)/m) = u_{\mathrm{crit}}$; there is no such zero if $u_{\mathrm{crit}}\le\Delta$. If $R \ge R_{\mathrm{crit}}$, then $h' > 0$ on $(R/\bd(\bone), \infty)$, so the unique minimizer is $\bar{r}^* = R/\bd(\bone)$, giving item~1. If $R < R_{\mathrm{crit}}$, then $h'$ crosses zero at $\bar{r}^* = R_{\mathrm{crit}}/\bd(\bone) > R/\bd(\bone)$ (corresponding to $u^* = u_{\mathrm{crit}}$), yielding item~2.
\end{proof}

\section{Partial recovery}
\label{sec:partial}

We compare partial recovery under two success criteria and two broadcast constraints for unicast index coding on a digraph $D = ([m], E)$ with equal message rates $r_i = r > 0$.

Fix a target fraction $\alpha \in (0, 1]$ and put $t := \lceil \alpha m \rceil \in [m]$. Consider two natural operational requirements for blocklength-$k$ nonlinear index codes on uniform messages $X_i \sim \Unif(\bits^{\lceil kr \rceil})$:
\begin{itemize}
  \item \textbf{High-probability partial recovery (rate $R_{\mathrm{hp}}^*(D, \alpha, r)$):} Broadcast length at most $\lfloor kR \rfloor$ bits, requiring $P_{\mathrm{hp}}^{(k)}(\alpha, R) := \Pr[\sum_{i=1}^m \ind\{\hat{X}_i = X_i\} \ge \alpha m] \to 1$ (or merely $P_{\mathrm{hp}}^{(k)} \ge 2^{-o(k)}$).
  \item \textbf{Fixed-length expected-fraction recovery (rate $R_{\mathrm{exp,fix}}^*$):} Broadcast length at most $\lfloor kR\rfloor$ bits, requiring $\E[N]\ge\alpha m-o(1)$ for the number $N$ of receivers that decode correctly.
  \item \textbf{Expected-fraction entropy-constrained recovery (rate $R_{\mathrm{exp}}^*(D, \alpha, r)$):} Arbitrary (possibly variable-length) broadcast $Z$ with entropy $H(Z) \le kR$, requiring $\E[\sum_{i=1}^m \ind\{\hat{X}_i = X_i\}] \ge \alpha m - o(1)$.
\end{itemize}

\begin{theorem}[Partial recovery]
\label{thm:partial}
Let $D = ([m], E)$ be a loopless directed graph, $r > 0$, $\alpha \in (0, 1]$, and $t = \lceil \alpha m \rceil$.
\begin{enumerate}
  \item For every $R \ge 0$, the strong-converse exponent is
  \[
    \lim_{k \to \infty} -\frac{1}{k}\log P_{\mathrm{hp}}^{(k)}(\alpha, R)
    = \min_{S \subseteq [m] :\, |S| = t} \Bigl[\bd(\bone_S)\,r - R\Bigr]_+,
  \]
  where $\bone_S \in \bits^m$ is the indicator vector of $S$. In particular,
  \[
    R_{\mathrm{exp,fix}}^*(D,\alpha,r)=R_{\mathrm{hp}}^*(D, \alpha, r) = \min_{S \subseteq [m] :\, |S| = t} \bd(\bone_S)\,r.
  \]
  \item If $D$ is vertex-transitive, then
  \[
    R_{\mathrm{exp}}^*(D, \alpha, r) = \alpha r\,\bd(\bone).
  \]
  \item For every directed cycle $C_m$ ($m \ge 3$) and every integer $1 \le t \le m - 1$ ($\alpha = t/m$),
  \[
    R_{\mathrm{exp}}^*(C_m, t/m, r) = \frac{t(m-1)}{m}\,r \;<\; t r = R_{\mathrm{hp}}^*(C_m, t/m, r).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part (1).} For the converse, whenever at least $t$ receivers decode simultaneously, some subset $S \subseteq [m]$ of size $|S| = t$ succeeds simultaneously. For fixed $S$ use Theorem~\ref{thm:sc-lossless} on the full message vector $r\bone$, with singleton lists on $S$ and full-message lists of rates $\lceil kr\rceil/k$ off $S$. Receiver side information is left unchanged. The resulting effective demands are $r\bone_S$. By a union bound over the $\binom{m}{t}$ subsets,
\[
  P_{\mathrm{hp}}^{(k)}(\alpha, R) \le \binom{m}{t} \max_{|S| = t} \min\bigl\{1,\ 2^{\lfloor kR \rfloor - k r \bd(\bone_S)}\bigr\}
  \le \binom{m}{t} 2^{-k \min_{|S|=t} [\bd(\bone_S)r - R]_+}.
\]
For achievability, fix a subset $S^*$ attaining $\min_{|S|=t} \bd(\bone_S)$ and apply the achievability scheme of Theorem~\ref{thm:sc-lossless} with demand vector $r \bone_{S^*}$, ignoring messages outside $S^*$ in the code and supplying any unused side information by fixed dummy values. Below this threshold the upper bound gives $\Pr[N\ge t]=o(1)$ for every fixed-length code. Thus $\E N\le t-1+m\Pr[N\ge t]=t-1+o(1)<\alpha m$ for large $k$. Above the threshold, the same high-probability code achieves the expected-fraction target. This proves the fixed-length equality for every digraph.

\emph{Part (2).} Let $p_i := \Pr[\hat{X}_i = X_i]$ be the decoding probability of receiver $i$, so $\frac{1}{m}\sum_{i=1}^m p_i \ge \alpha - o(1)$. By Fano's inequality for each receiver $i$ (given $(Z, X_{\Gamma_i})$),
\[
  I(X_i;Z,X_{\Gamma_i})
  = H(X_i) - H(X_i \mid Z,X_{\Gamma_i})
  \ge p_i\lceil kr\rceil - \Hbin(p_i).
\]
By Theorem~\ref{prop:borel-mi}, $\Aut(D)$-symmetrization, convexity, and positive homogeneity of $\bd$,
\[
  kR \ge H(Z) \ge I(X; Z) \ge \bd\bigl(((p_i \lceil kr \rceil - 1)_+)_i\bigr)
  \ge \left(\frac{1}{m}\sum_{i=1}^m p_i\right) kr\,\bd(\bone) - \bd(\bone).
\]
Dividing by $k$ and letting $k \to \infty$ gives $R \ge \alpha r\,\bd(\bone)$. Conversely, with independent probability $\alpha$ broadcast an optimal zero-error index code for all $m$ receivers ($kr\bd(\bone) + o(k)$ bits) and with probability $1 - \alpha$ broadcast a $1$-bit erasure flag; then $\E[\sum_i \ind\{\hat{X}_i = X_i\}] \ge \alpha m$ and $H(Z) \le \Hbin(\alpha) + \alpha(kr\bd(\bone) + o(k)) = k(\alpha r\bd(\bone) + o(1))$.

\emph{Part (3).} On $C_m$ ($m \ge 3$), $\beta_{C_m}(\bone) = m - 1$, whereas every proper subset $S \subsetneq [m]$ of size $1 \le t \le m - 1$ induces a directed forest (acyclic subgraph), forcing $\beta_{C_m}(\bone_S) = |S| = t$. By Part~(1) this strict gap disappears if both criteria use fixed-length broadcasts. The entropy constraint permits spending the cost of full decoding only on a fraction of blocks.
\end{proof}

\section{A common noisy channel}
\label{sec:channel}

Let all receivers observe the same length-$N$ output of a discrete memoryless channel of capacity $C$, or of an AWGN channel under an average input power constraint with its usual capacity. The bandwidth ratio is $\rho=\lim N/M>0$.

\begin{theorem}[Noisy separation under an integrable reconstruction condition]
\label{thm:jsic}
Under the assumptions of Theorem~\ref{thm:separation}, any code achieving expected distortions $\Delta_i$ must satisfy $\bh((R_i(\Delta_i+))_i)\le\rho C$. Conversely, strict inequality suffices if each point-to-point operating point can be approached by deterministic finite-codebook quantizers such that every reconstruction letter used has finite marginal distortion $\E d_i(X_i,\hat x)$. This condition holds for bounded distortion and for Gaussian sources with squared error.
\end{theorem}

\begin{proof}
For the converse, apply the block mutual-information inequality exactly as in the noiseless case, with $Z=Y^N$ the channel output. With independent shared randomness, include it in $Z$ and apply the capacity bound conditionally (and power concavity after averaging). Data processing and the channel capacity bound give $I(X^M;Y^N)\le I(S^N;Y^N)\le NC$. Here $S^N$ denotes the channel input; the last inequality follows by memorylessness and, in the AWGN case, concavity in the power budget.

For achievability, fix one sufficiently long point-to-point quantizer blocklength and one finite index code for these quantizer indices whose resulting rate is strictly less than $\rho C$. Fix their finite reconstruction codebooks first, then repeat the whole concatenated code on many independent source blocks. Protect the concatenated broadcast by a point-to-point channel code of vanishing maximal error. If the channel decoder outputs an incorrect message, the index decoders still output reconstruction blocks from the same fixed quantizer codebooks (define an arbitrary codebook index at invalid decoder inputs). For every source tuple, the conditional probability of this event is at most the maximal channel error $\eta_N$. The expected excess distortion caused by it is bounded by $\eta_N$ times the expected per-symbol maximum distortion over the finite set of reconstruction letters. This expectation is finite and independent of the number of repeated blocks. The bound tends to zero. Any remainder shorter than the fixed source blocklength is reproduced with reference letters, at an $o(1)$ cost in mean distortion. Take a diagonal sequence of fixed codebooks approaching the desired distortion operating point. The standard maximal-error capacity theorem supplies the channel codes (with the power bound per codeword in the AWGN case).
\end{proof}

\begin{remark}[Why a single fallback letter does not suffice]
Let $P(X=0)=1/2$ and $P(X=x)=2^{-x-1}$ for $x\ge1$. With two possible reconstruction letters set $d(x,a)=1$, $d(0,b)=0$, and $d(x,b)=2^x$ for $x\ge1$. One noiseless bit per source symbol attains distortion $1/2$, and $a$ is a square-integrable reference. But on any finite block of a binary symmetric channel with crossover probability in $(0,1/2)$, every output string has conditional probability bounded away from zero as a function of the channel blocklength, uniformly over the input. For a receiver without side information, choosing $b$ at any coordinate on any output of positive probability therefore gives infinite expected distortion at that coordinate. Always choosing $a$ gives distortion $1$. Thus the strict rate inequality alone does not imply noisy achievability for general unbounded distortions.
\end{remark}

\section{Open question: heterogeneous distortion targets}
If two receivers demand the same source at distinct distortion levels, sending only its finest description can waste rate. Tian, Chen, Diggavi, and Shamai analyze layered separation in general networks with approximate guarantees \cite[Section~VI]{TCDS14}. In our model, for successively refinable sources, separately forming nested descriptions and then index coding the layers gives an upper bound. Is this architecture optimal for arbitrary groupcast side information?

A two-source benchmark illustrates what the layers buy. Let independent sources $X,Y$ be demanded as follows: a receiver with no side information wants $X$ at a coarse distortion, a receiver knowing $Y$ wants $X$ at a finer distortion, and a receiver knowing $X$ wants $Y$. Write $r_b,r_f$ for the two point-to-point rates of $X$, with $r_b\le r_f$, and $r_Y$ for that of $Y$. If $X$ is successively refinable at these targets, the optimal rate is
\[
  \max\{r_f,\ r_b+r_Y\}.
\]
Indeed, send the base layer of $X$ uncoded and XOR the refinement with the description of $Y$, padding the shorter message. Both receivers in the exchange can compute the other quantized description using their raw side information. For the converse, the fine receiver gives $I(X^M;Z\mid Y^M)\ge M(r_f-o(1))$. The coarse receiver and the receiver demanding $Y$ give $I(X^M;Z)\ge M(r_b-o(1))$ and $I(Y^M;Z\mid X^M)\ge M(r_Y-o(1))$. The sum of the last two mutual informations is $I(X^M,Y^M;Z)\le H(Z)$, while $I(X^M;Z\mid Y^M)\le H(Z)$. These yield the two lower bounds. General groupcast patterns need a converse that uses the different layer demands without collapsing them into a single demand per source.

\section*{AI Disclosure}
ChatGPT was used in drafting and revising the manuscript, including in developing and checking the local-test and mutual-information arguments, the source--channel treatment, and the exponent proofs. It also assisted with the non-Shannon consequence and the fixed-length partial-recovery argument. Claude (Anthropic) was used to check the proofs, the numerical constants and the bibliography, and to prepare this version. The author is responsible for the final mathematical and bibliographic content.

\begingroup
\small
\setlength{\parskip}{0pt}

\endgroup

\end{document}